\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Simultaneous adelic surjectivity for Yun's exceptional families},
 pdfsubject={Independence of specializations of the G2 and E8 local systems over the rationals}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\GQ}{\operatorname{Gal}(\overline{\Q}/\Q)}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\gr}{\mathfrak g}
\newcommand{\mc}[1]{\mathcal{#1}}
\newcommand{\GG}{\mathcal T}
\newcommand{\proj}{\mathbf P}
\newcommand{\Ht}{\mathrm H}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{16}{19}\selectfont\bfseries Simultaneous adelic surjectivity for Yun's exceptional families\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Yun's exceptional Galois representations of types \(G_2\) and \(E_8\) depend on a
rational parameter \(x\ne 0,1\) and a prime \(\ell\). We prove that for
almost all positive integers \(x\) the images are the full groups
\(G_2(\Z_\ell)\) and \(E_8(\Z_\ell)\). The same set of integers works
for every prime above a fixed bound.

Our main result is that all these representations are independent.
For each such pair \((x,\ell)\), choose an arbitrary element of each
group. A single automorphism of \(\overline{\Q}\) realizes all these
choices simultaneously. We also prove that we can include almost all
rational parameters. Among positive integers up to \(N\) and among
rationals of height at most \(N\), the fraction omitted is \(O(1/\log N)\).
\end{abstract}

\section{One automorphism for all the choices}\label{intro}

Choose two distinct integers \(x\) and \(y\) greater than one. Yun's
construction \cite[Main Theorem~1.2]{Yun} gives two maps from the
absolute Galois group of the rationals to \(E_8(\Q_\ell)\), one at
\(x\) and one at \(y\). For large primes \(\ell\), both maps take
values in \(E_8(\Z_\ell)\) in the model of \sect{geometric}.
Can a Galois automorphism act trivially
at \(x\) and by any specified element at \(y\)? Even if both maps are
surjective, the answer would be no if the two actions coincided modulo
\(\ell\).

Now allow the two prescribed elements to vary with \(\ell\). Ask for
the same automorphism to realize all of them, and add a prescription
at every other integer we keep. We will show that one can keep almost
all integers. There is still complete freedom to prescribe the actions
in Yun's \(G_2\) family as well.

Write \(G_{\Q}=\GQ\), \(U=\proj^1_{\Q}\setminus\{0,1,\infty\}\) and
\(\GG=\{G_2,E_8\}\). For \(G\in\GG\), let
\(\rho_{G,x,\ell}\) denote the specialization at \(x\in U(\Q)\) of
Yun's group-valued local system, in his coordinate on \(U\).
In particular the regular unipotent local monodromy is at \(1\).
Here \(\Z_\ell\) denotes the ring of \(\ell\)-adic integers. We identify
the integral targets with split Chevalley groups on the two families
before specializing. Choices of paths for taking fibres only conjugate
the individual maps.

\begin{theorem}\label{integers}
There exist a constant \(L\) and a set \(X\subset\{2,3,\ldots\}\) with
\(\#(\{1,\ldots,N\}\setminus X)\ll N/\log N\) such that the map
\[
 G_{\Q}\ \xrightarrow{\ (\rho_{G,x,\ell})\ }
 \prod_{x\in X}\prod_{\ell>L}
       \bigl(G_2(\Z_\ell)\times E_8(\Z_\ell)\bigr)
 \tag{1}\label{product}
\]
is surjective. Here and below \(\ell\) runs over rational primes.
\end{theorem}

The same \(L\) works for every finite list of distinct members of \(X\),
however long the list. In field language, take any finite collection of
distinct triples \((x,G,\ell)\) from \eqref{product} and, for each, reduce
modulo an arbitrary positive power of \(\ell\). The corresponding Galois
extensions have the indicated full groups and are linearly disjoint
as a family. Conversely these finite assertions give \eqref{product}
by compactness. Chebotarev also gives primes realizing any such finite
list of conjugacy classes. The prime can depend on the finite list.

For \(x=a/b\) in lowest terms with \(b>0\) let
\(\Ht(x)=\max(|a|,b)\). There are \(\asymp N^2\) such rationals of
height at most \(N\). Even a height-density-one set could miss every integer.

\begin{theorem}\label{rationals}
One can choose \(L,X\) in Theorem~\ref{integers} and a single
\(Y\subset U(\Q)\) with \(Y\cap\Z=X\) such that
\[
 \#\{x\in U(\Q)\setminus Y:\Ht(x)\le N\}\ll N^2/\log N
\]
and \eqref{product} is still surjective with \(Y\) in place of \(X\).
\end{theorem}

We prove the integer assertion in \sect{productsec}. The extension to \(\Q\)
in \sect{rational} requires an additional way to tell two sorts of
ramification apart. Neither result supplies a numerical value of \(L\).

\subsection{What has to hold simultaneously}

Yun \cite[Theorems~1.2 and~1.4, \S\S5.4--5.6]{Yun} constructs
infinitely many Zariski-dense specializations at a fixed coefficient
prime. His inverse Galois argument obtains the full finite group for
each large \(\ell\) and then chooses a specialization. Guralnick and
Malle \cite[Theorems~1.2--1.3]{GM} obtain rigid generating triples
and realize the individual finite simple groups in explicit prime ranges.
In type \(G_2\), Dettweiler \cite[Theorem~2.7]{Det}
obtains the full integral image at a density-one set of coefficient
primes for a fixed parameter satisfying two local conditions.
We need every prime beyond a common bound.

The difference persists even with a finite exceptional set of
\emph{parameters} at each fixed large prime, as in the setting of
Cadoret and Tamagawa \cite[Corollary~1.6.2 and footnote~4]{CT}.
Such exceptional sets could, on counting grounds, cover all integers
as the prime varies. For related uniform results on the adelic indices
of individual fibres in abelian families see
Zywina \cite[Theorem~1.1]{Zywina} and
Landesman, Swaminathan, Tao and Xu \cite[Theorem~1.1]{LSTX}.

Three recent preprints are particularly close. Zheng
\cite[Theorems A--B and \S6]{Zheng} gives a projective realization and
reports full Zariski closure for these two families at every coefficient
prime on a common density-one set. Following his \S6, we combine
regular inertia with a Frobenius whose nontrivial adjoint eigenvalues
are distinct. We also use his observation that one can impose the
Frobenius condition by specifying residues at split primes.
Zariski density alone gives no control on a
reduction modulo \(\ell\). We show how these two elements can force the
entire finite group. We strengthen the Frobenius condition to let the
inertia prime vary freely. This is what makes a quantitative estimate
possible.

Pineda Montoya \cite[\S\S4--7, Corollary~8.1 and \S10]{Pineda}
studies independence of the algebraic groups of these motives
in finite patterns and constructs an infinite sequence with independence
on every finite subsequence under the hypotheses there. His discussion
leaves integral saturation open. Templeton
\cite[\S13, Theorem~14]{Templeton} gives a strong diversity result for
a fixed nonsolvable cover on a set of positive lower density, using
inertia to separate specializations over the maximal solvable extension.
Here we require one set of density one for all the covers and all their
congruence levels. Our proofs use Yun's geometric results and classical
comparison theorems. They do not require the conclusions of these recent
preprints or a general integral Mumford--Tate theorem.

\subsection{Two problems with different solutions}

For one parameter we must force both integral images to be full
at all large primes. Many small coefficient primes can be treated by
counting points on curves. For the unbounded tail we need a different
test. One good reduction of the parameter will control all sufficiently
large \(\ell\), even when the parameter has bad reduction at \(\ell\).
The point where this could fail is a one-dimensional character arising
from a proper parabolic subgroup. In \sect{local} we prove a bound on a
fixed power of every such character, uniformly in the parameter.

For several parameters we must prevent two surjections onto the
same simple group from agreeing up to an automorphism of that group.
Here we use the primes dividing \(x\) and \(x-1\). We leave the coefficient prime itself out of the comparison. The following argument
explains why losing \emph{any one} prime is harmless for almost all integers.

\section{Separating the integer parameters}\label{separation}

For a rational prime \(p\) let \(I_p\) be an inertia group at \(p\)
in \(G_{\Q}\). Its conjugacy class is independent of the extension of
the valuation that defines it. Write \(\bar\rho\) for reduction modulo
\(\ell\). For both groups and the integer parameters \(x\) under
consideration, we prove in \sect{contact} that the following table
holds for \(p\notin S\cup\{\ell\}\), where \(S\) is a fixed finite set.
Here \(v_p\) is normalized by \(v_p(p)=1\).
\[
\begin{array}{c|ccc}
 &p\nmid x(x-1)& v_p(x)=1&v_p(x-1)=1\\ \hline
|\bar\rho_{G,x,\ell}(I_p)|&1&\text{even}&\ell
\end{array}                                                     \tag{2}\label{labels}
\]
The three answers are distinct since \(\ell\) is odd. For instance,
a prime outside \(S\cup\{\ell\}\) dividing \(x\) once and \(y-1\)
once distinguishes \(x\) from \(y\). We make no use here of entries
at repeated prime factors. Comparing local ramification to distinguish
\(G_2\) specializations goes back to Dettweiler and Katz
\cite[Appendix, Theorem A.1 and Corollary A.2]{DR}.
We will allow repeated factors and a missing prime that can change
with the pair being compared.

For an integer \(m>0\), let \(R(m)\) be the product of the \emph{full}
prime powers \(p^{v_p(m)}\) with \(p\in S\) or \(v_p(m)\ge2\).
Set \(\delta=1/100\). We retain only integers satisfying
\[
                      R(x(x-1))\le x^\delta .                   \tag{3}\label{thin}
\]

\begin{lemma}\label{square}
Condition \eqref{thin} discards \(O(N^{1-\delta/9})\) integers
\(2\le x\le N\). For primitive pairs \(a,b\) with \(b>0\) and
\(a(a-b)\ne0\), the corresponding restriction
\[
            R(|ab(a-b)|)\le\Ht(a/b)^\delta
\]
discards \(O(N^{2-\delta/9})\) pairs of height at most \(N\).
\end{lemma}

\begin{proof}
Let \(s(m)\) be the largest integer with \(s(m)^2\mid m\).
Then \(R(m)\le(\prod_{p\in S}p)s(m)^3\), since
\(e\le3\lfloor e/2\rfloor\) for \(e\ge2\).
On a dyadic interval of heights \((T,2T]\), the two or three
nonzero factors are pairwise coprime in absolute value. Failure
therefore gives one factor divisible by \(j^2\) for some
\(j\gg_S T^{\delta/9}\). The number of possible absolute values
up to \(4T\) is at most \(\sum_j 4T/j^2\ll T^{1-\delta/9}\)
over this range. In the pair problem each such value costs \(O(T)\)
choices. Sum over the dyadic intervals.
\end{proof}

\begin{lemma}\label{height}
After a fixed initial segment is omitted, no two distinct retained integers
have equal kernels of the residual representations for the same type and
coefficient prime, provided \eqref{labels} holds.
\end{lemma}

\begin{proof}
Suppose \(x<y\) have equal kernels. In particular each \(I_p\) has
the same image order on both sides. Put \(R_z=R(z(z-1))\).
One of \(y,y-1\) is prime to \(\ell\). Each prime factor of this
integer outside \(R_y\) occurs just once and must divide \(x(x-1)\)
by \eqref{labels}. Thus
\[
             y-1\le R_y x(x-1)\le y^\delta x^2,
                    \qquad y\le x^3
\]
for \(x\) sufficiently large. This first estimate lets us measure both
exceptional parts on the scale of the smaller integer.

The useful ratio is obtained by dividing \(x/y\) by
\((x-1)/(y-1)\). It is close to one even if \(y\) is much larger
than \(x\). Write
\[
                 C=\frac{x(y-1)}{y(x-1)}
                   =\frac{A\ell^j}{B}>1,\qquad
                 (A,B)=1,\quad \ell\nmid AB .                    \tag{4}\label{ratio}
\]
Take \(A,B>0\). Away from \(\ell\), each prime outside \(R_xR_y\)
cancels exactly by the three different entries in \eqref{labels}.
At every remaining prime other than \(\ell\) the absolute valuation
of \(C\) is at most twice its valuation in \(R_xR_y\). Indeed a
single occurrence on one side facing a repeated factor of exponent
\(e\) on the other costs at most \(e+1\le2e\).
Consequently
\[
                  A,B\le (R_xR_y)^2\le x^{8\delta}.
\]
There is no estimate on \(j\). If \(j\ge0\) the reduced denominator
is \(B\). If \(j<0\) the numerator is \(A\), and the denominator is
smaller since \(C>1\). In either case
\[
          x^{-8\delta}\le C-1=\frac{y-x}{y(x-1)}<\frac1{x-1},
\]
which fails for all sufficiently large \(x\).
\end{proof}

\section{Two elements that force a full residual image}\label{group}

We give the group argument before constructing the two elements.
For \(G\in\GG\) let \(r=\operatorname{rank}G\), \(D=\dim G\),
and \(\gr=\Lie G\). We use standard root theory for split groups
\cite{Conrad,Milne}, always outside finitely many small characteristics.
Both groups are simple, simply connected and adjoint. In particular
their finite groups of points over large prime fields are nonabelian
simple and generated by root elements of order \(\ell\), by Chevalley's theorem \cite{Chevalley} as recorded in \cite[\S5, (5.2)--(5.6)]{Steinberg}.
We work in a fixed faithful matrix model, with equations of bounded
degree, for example the adjoint model.

\subsection{From spanning to surjectivity}

For a unipotent matrix \(u\), the logarithm of \(u\) and the exponential
of \(t\log u\) mean the usual truncated polynomials. The matrix size
is fixed and \(\ell\) exceeds it. For \(t\in\F_\ell\) this exponential
is the corresponding power of \(u\). In particular if \(u\in G(\F_\ell)\),
then \(\exp(t\log u)\in G\) for all \(t\) over the algebraic closure.
Indeed the equations of \(G\), with the inverse given by changing the
sign of \(t\), have bounded degree on this curve. Vanishing at all
\(\ell\) arguments forces polynomial identities. Differentiating at
zero gives \(\log u\in\gr\).

\begin{lemma}\label{span}
For large enough \(\ell\), a subgroup \(\Gamma\subset G(\F_\ell)\)
whose unipotent logarithms span \(\gr\) equals \(G(\F_\ell)\).
A closed subgroup of \(G(\Z_\ell)\) surjecting onto \(G(\F_\ell)\)
equals \(G(\Z_\ell)\).
\end{lemma}

\begin{proof}
Select a basis \(N_1,\ldots,N_D\) among the logarithms. The polynomial map
\[
           (t_1,\ldots,t_D)\longmapsto
                       \prod_{j=1}^D\exp(t_j N_j)
\]
has differential of rank \(D\) at zero. Select \(D\) matrix entries
with a nonzero Jacobian determinant there. This determinant has bounded
degree, so it is nonzero at \(\ell^D-O(\ell^{D-1})\) rational inputs.
In each fibre of the projected map, such inputs are isolated solutions.
Their number is bounded in terms of the degrees by affine B\'ezout.
For this version one can intersect successively with the equations,
retaining components on which the next equation vanishes identically.
The sum of the degrees grows by at most the degree of each equation,
by projective closure and the hypersurface inequality.

All these rational inputs map into \(\Gamma\). Thus
\(|\Gamma|\gg\ell^D\), giving bounded index by the order formula
\(|G(\F_\ell)|\ll\ell^D\). The action on cosets then kills every
root element of order \(\ell\) and must be trivial.

For lifting, write \(K_j=\ker(G(\Z_\ell)\to G(\Z/\ell^j\Z))\).
By smoothness \(K_j/K_{j+1}\) is the additive Lie algebra over
\(\F_\ell\). It is irreducible under \(G(\F_\ell)\). Indeed stability
under the root subgroups over the prime field implies stability under
the algebraic root subgroups by polynomial interpolation. Differentiating
makes the subspace an ideal. The Lie algebra is simple in the
characteristics under consideration. This last fact also follows by
spreading out the closed schemes of proper nonzero ideals in the
Grassmannians, which have empty generic fibre.

Lift a root element \(x_\alpha(1)\) modulo \(\ell\) to an element
\(g\) of the closed subgroup. Modulo \(K_2\), the error in raising
this lift to the \(\ell\)-th power is the sum of the translates of
one vector by the powers of a unipotent adjoint operator \(A\).
The sum operator \(1+A+\cdots+A^{\ell-1}=(A-1)^{\ell-1}\) is zero
for \(\ell>D+1\). Hence \(g^\ell\equiv x_\alpha(\ell)\pmod{K_2}\).
The subgroup meets the first layer nontrivially and therefore fills
it. For \(j\ge1\), taking \(\ell\)-th powers induces the identity
between successive Lie algebra layers by binomial expansion. This
fills every layer, proving the assertion by closedness.
\end{proof}

\subsection{Getting the span}

An element \(s\in G(\F_\ell)\) will be called separating if its
adjoint characteristic polynomial has exactly \(r\) roots equal
to 1, counted with multiplicity, and the other roots are pairwise
distinct and different from 1. This is the condition in Zheng
\cite[(6.1)]{Zheng}. A regular unipotent element is one whose
centralizer has dimension \(r\).

\begin{proposition}\label{detect}
For all sufficiently large \(\ell\), suppose that
\(\Gamma\subset G(\F_\ell)\) contains a separating element \(s\)
and a regular unipotent \(u\), and that no proper parabolic over
\(\overline{\F}_\ell\) contains \(\Gamma\). Then \(\Gamma=G(\F_\ell)\).
\end{proposition}

\begin{proof}
The semisimple part of \(s\) has a maximal torus \(T\) as connected
centralizer, since no root takes the value 1. The unipotent part
normalizes \(T\), hence is trivial for \(\ell\) greater than the Weyl
group order. On \(\gr\) the eigenspaces of \(s\) are the individual
root lines and \(\Lie T\).

Over \(\overline{\F}_\ell\) put
\[
            W=\langle\Ad(\gamma)\log u:\gamma\in\Gamma\rangle,
                 \qquad J=\operatorname{Stab}_G(W)_{\rm red}.
\]
The reason for using \(s\) is that any \(s\)-stable subspace is
\(T\)-stable, even inside the repeated eigenspace where \(T\) acts
trivially. Thus \(T\subset J^\circ\). Since \(J\) contains
\(\Gamma\), the same bounded-degree interpolation as above puts the
whole connected subgroup \(\exp(t\log u)\) inside \(J^\circ\).
Here the additional equations simply say that the adjoint matrix
preserves \(W\).

Choose a Borel subgroup of \(J^\circ\) containing this additive
subgroup and extend it to a Borel of \(G\). The smaller Borel
contains a maximal torus of \(G\) since \(J^\circ\) has full rank.
Use this common torus for the positive roots of the larger Borel
and write \(U^+\) for its unipotent radical.

The projection of \(u\) on every simple-root coordinate of \(U^+\)
is nonzero. Otherwise the orbit under the larger Borel would lie
in a subvariety of \(U^+\) of codimension one, giving centralizer
dimension at least \(r+1\). Conjugation by the common torus therefore
gives every tuple with all simple coordinates nonzero. These tuples
generate the whole additive product of simple-root groups by taking
differences.

This product is the abelianization of \(U^+\). Indeed the simple
coordinates vanish on commutators. Conversely write any nonsimple
positive root as \(\alpha+\beta\), with \(\alpha\) simple and
\(\beta\) positive. In Chevalley coordinates the commutator
\([x_\alpha(t),x_\beta(v)]\) has \(\alpha+\beta\) coordinate
\(\pm(m+1)tv\), where \(m\) is the largest \(j\ge0\) with
\(\alpha-j\beta\) a root. This Lie bracket coefficient is nonzero
in our characteristics. All other factors have greater height
\cite[Proposition~5.1.14 and Remark~6.3.5]{Conrad}.
Descending induction on height therefore puts every nonsimple positive
root group in the commutator subgroup.

A subgroup of a nilpotent group that surjects on its abelianization
is the whole group. Indeed, if \(U^+=A\gamma_2(U^+)\), the commutators
of weight \(j\) modulo \(\gamma_{j+1}(U^+)\) can be taken in \(A\). Then
induction gives \(U^+=A\gamma_j(U^+)\) for every \(j\).
Apply this to the intersection of the smaller Borel with \(U^+\).
The smaller Borel is thus the larger one. Hence \(J^\circ\) is
parabolic or is \(G\). In the former case it is self-normalizing
\cite[Theorem~1.1.9]{Conrad},
so it contains \(\Gamma\). The hypothesis forces \(J^\circ=G\).
Simplicity now gives \(W=\gr\), and Lemma~\ref{span} applies.
\end{proof}

\section{A common integral realization}\label{geometric}

Our first uniformity issue concerns the integral model. An
\(\ell\)-adic realization at one rational point gives no preferred
lattice at the next point. Even a description by cohomology at every
point would leave open whether the set of bad reduction primes of
the \emph{family} depends on \(\ell\). We fix both choices here.

Write \(n\) for the dimension of the faithful representation used by Yun,
the standard representation of \(G_2\) and the adjoint of \(E_8\). Put
\(d=2h^\vee-2\), where \(h^\vee\) is the dual Coxeter number.
We use geometric Frobenius for weights and invert its eigenvalues
when passing to arithmetic Frobenius.

\begin{proposition}[Uniform comparison]\label{comp}
For the two families there are a finite Galois extension \(K/\Q\),
a nonempty open \(V\subset U_K\) and a finite set \(S\) of rational
primes, including \(2\) and the primes ramified in \(K\), with the
following properties for all sufficiently large \(\ell\).
\begin{enumerate}
\item The representations of the \'etale fundamental group \(\pi_1(U)\) take values in
\(G(\Z_\ell)\) in a common family model for each \(G,\ell\).
The geometric image is all of \(G(\Z_\ell)\).
The geometric loops at \(0,1,\infty\) have a rational Betti
description independent of \(\ell\).
\item Over \(V\) the faithful representation is carried by
\(H^d(d/2)\) of one fixed smooth projective family per type,
in the sense of an injection of local systems. The adjoint is a
subrepresentation of the endomorphisms of the faithful representation.
\item There is a model of \(V\) over \(\mathcal O_K[S^{-1}]\)
on which the faithful systems extend after inverting \(\ell\).
At a point of this model over a rational prime \(q\notin S\) split
completely in \(K\), with residue field \(\F_q\), the adjoint
Frobenius polynomial is rational and the same for all \(\ell\ne q\)
in our range. Its roots have absolute value 1 at every complex
embedding. A fixed power of \(q\) makes them algebraic integers.
\end{enumerate}
The integral groups in (1) can be identified with the split groups
separately at each \(\ell\), independently of the parameter.
\end{proposition}

\subsection{Removing a multiplicity before taking a lattice}\label{frame}

We specify the inputs from the published version of Yun
\cite[\S\S2.6.3, 3.2.5, 4.2.3]{Yun}.
Fix his rational base point for the frame construction, available
by the argument following his (3.7). This gives a smooth family
\(\eta:\mc Y\to U\) of quasi-projective varieties of dimension \(d\).
There are two commuting actions of the finite frame group. Let \(A\)
be its group of geometric points and \(z\) its distinguished central
element of order two. Enlarge \(K\) once so both frame groups become
constant. We use the eigensheaf calculation over this field and the
geometric monodromy theorem over an algebraic closure.

The group \(A\) is a central extension of a group of order \(2^r\)
by \(\langle z\rangle\). In both types its commutator pairing on
the quotient is nondegenerate. Thus over algebraically closed
coefficients of characteristic zero there is just one irreducible
module \(V_o\) on which \(z\) acts as \(-1\). The odd block of the
group algebra is \(\End(V_o)\) and has dimension \(2^r\). Over
\(U_K\), after coefficient extension, Yun's Theorem~4.2(1) and
Proposition~4.4, in particular (4.13), give
\[
 \left(R^d\eta_!\Q_\ell\right)_{\rm odd}(d/2)
           \simeq \End(V_o)\otimes \mc E_{\ell}.                 \tag{5}\label{odd}
\]
Here \(\mc E_\ell\) is the faithful local system just described.
The two frame actions on the matrix factor are left multiplication
and inverse right multiplication. In particular the diagonal acts
by conjugation. The multiplicities in \eqref{odd} are substantial.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Type&\(r\)&\(d\)&\(|A|\)&\(\dim V_o\)&Odd rank&Rank after projection\\
\midrule
\(G_2\)&2&6&8&2&28&7\\
\(E_8\)&8&58&512&16&\(63\,488\)&248\\
\bottomrule
\end{tabular}
\end{center}

To select just the scalar matrices, use
\[
        P=\frac{1-(z,1)}{2}\ \frac{1}{|A|}\sum_{a\in A}(a,a),
        \qquad W_\ell=P R^d\eta_!\Q_\ell(d/2).                  \tag{6}\label{proj}
\]
Here \((a,b)\) denotes the operator from the two frame actions.
The two averaging operators commute. They are idempotent and their
product is Galois invariant since Galois permutes the diagonal
elements and fixes \(z\). Thus \(P\) acts over \(\Q\) in the
arithmetic family and on rational Betti cohomology, with denominators
only at two. On the matrix factor \(\End(V_o)\) in \eqref{odd},
the diagonal average projects onto the scalar line by Schur's lemma.
Its image on the entire odd part is therefore one copy of
\(\mc E_\ell\), of rank \(7\) or \(248\). Compare Severn's use of
the quaternionic odd block for \(G_2\) \cite{Severn}.

We explain these choices because three details in \cite{Yun} affect
the integral argument. First, the rank in the discussion preceding
(5.10) must be taken after selecting a copy in (4.13). Second,
\eqref{proj} gives the projection onto the identity line directly.
Reading the coefficients displayed in \cite[\S4.3.2]{Yun} as those of
the group basis with the ordinary trace character would act on the
identity by \(1/\dim V_o\). Indeed the average of
\(\tr(g)\,g\) on \(V_o\) is scalar, with trace one by character
orthogonality since \(V_o\) is self-dual. The diagonal average avoids
the normalization issue.

Third, we need no extension of an individual \(V_o\) to the
arithmetic semidirect product in \cite[Lemma~2.7]{Yun}. The vanishing
of \(H^2\) of a cyclic group of order two with divisible trivial
coefficients does not pass in general to products of such groups.
For example \((-1)^{a_1 b_2}\) on \((\Z/2)^2\) is a nonsymmetric
cocycle and hence cannot be a coboundary. This concerns the inference
used there, leaving open what other arguments may give for a particular
frame. Over \(K\) the action on the frame group is trivial. The
arithmetic extension needed here will follow from geometric density
and the trivial centre of \(G\).

\subsection{From the Betti group to arithmetic monodromy}\label{betti}

Use \eqref{proj} in the complex family to obtain a rational local
system \(W_B\). Comparison for compact supports respects the two
frame actions. One can first compare on a smaller open by the
compactification below, then use surjectivity on geometric fundamental
groups from the smaller open. Fix a rational basis at a base point
and let \(H\subset\GL(W_B)\) be the Zariski closure of the topological
image. Polynomial relations on rational matrices commute with extension
of the scalar field, by expanding their finitely many coefficients
in a rational basis of their span. Comparison, density of topological
monodromy in the geometric fundamental group and
\cite[Theorem~5.7]{Yun} identify \(H\) geometrically with \(G\) in the
faithful representation. In particular the matrices of the three
loops are fixed rational matrices. We do not need to assume \(H\)
split over \(\Q\).

Since the geometric fundamental group is normal, the arithmetic
action on \(W_\ell\) normalizes \(H_{\Q_\ell}\). Conjugation therefore
defines a homomorphism
\[
     \pi_1(U)\longrightarrow
         \operatorname{Aut}(H_{\Q_\ell})(\Q_\ell)=H(\Q_\ell).
\]
The equality uses the absence of diagram automorphisms and the
trivial centre. On geometric elements this is the given group-valued
map. Two such extensions differ on each element by an element
centralizing the geometric image, hence coincide. In particular this
recovers the specialization family of \cite[Main Theorem~1.2]{Yun}
up to the identifications made there. It can equally be used to define
the arithmetic extension directly. Over \(K\), \eqref{odd} shows
that \(W_\ell\) itself is the faithful representation of this map,
up to coefficient extension. The adjoint action is the action on
\(\Lie H\subset\End(W_\ell)\), so scalar choices in the arithmetic
linear representation do not affect it.

Spread \(H\) as a closed reductive subgroup in the chosen basis
away from finitely many primes. For example spread a split
identification and its inverse after a finite splitting extension
and descend away from its ramification. At every remaining \(\ell\)
the model is split over \(\Z_\ell\). The scheme of isomorphisms
from the split group is a smooth torsor under its connected
automorphism group. It has a point over the residue field by Lang's
theorem and lifts over \(\Z_\ell\) by smoothness
\cite[Corollary~17.98]{Milne}, \cite[Theorem~7.1.9]{Conrad}.

Only finitely many denominators occur in generators of the Betti
image and their inverses. In the adjoint embedding take the logarithm
of the loop at 1, a regular unipotent by \cite[Proposition~5.3]{Yun}.
Its logarithm belongs to the Lie algebra by polynomial interpolation
on integer powers in characteristic zero. The span of its Betti
conjugates is a nonzero \(H\)-stable subspace, hence is the entire
Lie algebra. Choose a basis of conjugates once. For all sufficiently
large \(\ell\) they remain a basis on reduction. Lemma~\ref{span}
therefore proves full integral geometric image.

To check the arithmetic lattice, the arithmetic image normalizes
this full geometric group. Each of its adjoint matrices takes the
integral Lie lattice to a lattice stable under that group.
The two lattices are homothetic. Rescale one to lie in the other
with nonzero reduction, then use residual irreducibility from
Lemma~\ref{span} and Nakayama's lemma. The adjoint determinant is
one, so no change of lattice is possible. Since the adjoint embedding
is a closed immersion away from finitely many primes, the arithmetic
image lies in \(H(\Z_\ell)\) as required. This establishes part (1)
of Proposition~\ref{comp}.

\subsection{One projective family and compatible good fibres}\label{spread}

For later use at primes of bad reduction, we need an injection into
the cohomology of a smooth projective variety in a \emph{fixed}
family. This requires less than a Chow projector. Here we use
the compactification argument in \cite[\S4.3.1]{Yun} on the generic
fibre. Take a smooth projective compactification of that fibre with
strict normal crossings boundary by resolution in characteristic zero.
Spread out the compactification, its open part, the boundary components
and their intersections, and a projective embedding. After shrinking,
we obtain a smooth projective family \(\bar\eta\) on an arithmetic
open \(\mc V\) with generic fibre \(V\) as in the proposition.
We take an intersection of conjugate opens if necessary.
We can assume \(\mc V\) is obtained by removing finitely many
horizontal divisors from the model of \(U_K\) away from \(S\).
We spread the frame actions on the open family. They are not needed
on the compactification.

For every \(\ell\), invert \(\ell\) in this same model. The sheaves
\(R^i\eta_!\Q_\ell\) are lisse and commute with specialization there.
Indeed resolve the boundary by the alternating complex of its
intersections, then use the localization triangle with the
compactification. Each term uses smooth proper base change, hence
the same assertion holds for the total complex by the finite
spectral sequence. In particular this gives actual specialization
isomorphisms, a conclusion which would not follow merely by checking
that the graded pieces of a local inertia representation were
unramified.

Before the twist, every eigenvalue on the odd part of \(H^d_c\)
at a closed point has weight at most \(d\) by Deligne
\cite[Corollaire~3.3.4]{Deligne}. After twisting, the determinant
of that part is one. In fact it is one over \(V\) by \eqref{odd}
since the frame group is split and \(G\) is semisimple. This
identity persists over \(\mc V[1/\ell]\) by surjectivity of
the fundamental group map from the generic fibre of the base.
A connected finite \'etale cover of the normal base is integral
and stays connected over the generic point of the number ring.
Thus at each closed point and in every complex embedding the
normalized absolute values are at most one with product one.
They are all one.

It follows that the natural map
\[
                   R^d\eta_!\Q_\ell\longrightarrow
                          R^d\bar\eta_*\Q_\ell
\]
is injective on the odd part. Indeed at a closed point its kernel
comes from degree \(d-1\) of the proper boundary, with weights at
most \(d-1\). These weights cannot occur in the odd source.
The map is a morphism of lisse sheaves, so injectivity on that part
persists in characteristic zero. Applying \(P\) and twisting proves
part (2). In particular the projective carrier exists for a
characteristic-zero parameter even when its reduction at \(\ell\)
leaves the arithmetic open.

It remains to recover a rational polynomial independent of \(\ell\).
The odd part vanishes above degree \(d\). To see this over \(V\),
use \cite[(4.15) and the triangle following it]{Yun}. The shifted
odd intersection complex direct image is concentrated in degree zero.
The correction on the stratum finite over the base is in degrees
at most \(-2\), so the long exact sequence gives the assertion.
It persists by lissity.

At a good split residue point over \(\F_q\), subtract the point count
of the quotient by the central involution from the count of the open
fibre, over each \(\F_{q^j}\). By the trace formula
\cite[(1.4.5.1)]{Deligne} these integers are
the alternating Frobenius power traces on odd cohomology. Indeed the
invariant part computes the cohomology of the quotient by finite
pushforward and averaging. The open is quasi-projective, so this
finite quotient exists. All degrees below \(d\) have weights at most
\(d-1\). The middle degree has weight exactly \(d\) and \(d\) is even.
Hence the middle eigenvalues, with multiplicities, are determined by
these counts. More explicitly, the power sums determine the signed
multiplicities of all distinct nonzero eigenvalues by the Vandermonde
identity. Taking the weight-\(d\) part commutes with algebraic
conjugation and loses no middle eigenvalue to cancellation.

Over \(K\) the odd part is \(2^r\) copies of the projected part.
This assertion also holds at the residue point by lissity and the
surjectivity just used. Divide the middle power sums by \(2^r\)
and normalize by \(q^{-jd/2}\). Newton's identities give the
common rational polynomial of \(W_\ell\). In type \(E_8\) this is
the adjoint polynomial. In type \(G_2\) use
\(\bigwedge^2{\bf 7}\simeq{\bf 7}\oplus\gr\) to obtain it.
The injection into smooth projective cohomology gives integrality
of the eigenvalues before the twist. The two faithful representations
are self-dual, so inversion preserves their spectra. Thus multiplication
by \(q^d\) suffices for all the adjoint eigenvalues, in either
Frobenius convention. This proves part (3) and completes the proof of
Proposition~\ref{comp}.

\section{What a prime dividing the parameter sees}\label{contact}

Let \(x=a/b\in V(\Q)\), where by this notation we mean that the
rational point belongs to \(V\) after base change. Use coprime
integers \(a,b\) with \(b>0\). A prime dividing \(a\), \(a-b\) or
\(b\) is a place where the parameter approaches \(0\), \(1\) or
\(\infty\), respectively. The three integers are pairwise coprime.

\begin{proposition}\label{ram}
After enlarging \(S\) and the fixed lower bound for \(\ell\),
the following statements hold for every \(p\notin S\), \(p\ne\ell\).
If \(p\nmid ab(a-b)\), the residual representation is unramified.
At valuation one in the indicated factor, the image of inertia is
cyclic and has the following generators.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Factor&Point&Generator of residual inertia\\
\midrule
\(a\)&\(0\)&an element of even order\\
\(a-b\)&\(1\)&a regular unipotent of order \(\ell\)\\
\(b\)&\(\infty\)&a nonidentity, nonregular unipotent of order \(\ell\)\\
\bottomrule
\end{tabular}
\end{center}
At \(1\) the conclusion holds whenever \(v_p(a-b)>0\) is prime
to \(\ell\). All assertions are uniform in \(x,p,\ell\).
\end{proposition}

\begin{proof}
First work over \(K\). By \sect{spread} the conjugation action
on the Lie algebra kills inertia at each remaining generic vertical
point away from \(\ell\). The representation is faithful in the
adjoint model, so the same holds for its finite reductions.
On any horizontal divisors removed in passing from \(U_K\) to \(V\),
inertia is trivial because the original characteristic-zero system
is lisse on \(U_K\). Normalize the arithmetic model of \(U_K\)
away from \(S\) and \(\ell\) in the corresponding finite cover.
Normalization is finite by excellence. Purity of the branch locus
\cite[Tag 0BMB]{Stacks} makes the cover \'etale. This argument for
each finite quotient introduces no new exceptional primes. In
particular there is no omitted residue class at the auxiliary
horizontal sections.

We use the following monodromies of the fixed geometric loops
\cite[Propositions~5.3--5.5]{Yun}. At \(0\) the semisimple part is
a nonidentity involution. The eigenvalue \(-1\) survives on
reduction. At \(1\) the loop is regular unipotent, and at \(\infty\)
it is nontrivial unipotent and not regular. These distinctions
persist for all sufficiently large \(\ell\). In the rational marking
one can test nonidentity and the rank of \(\Ad(u)-1\) by minors.
Equivalently spread the centralizers of the fixed matrices, preserving
their dimensions away from finitely many primes. The unipotents
have order exactly \(\ell\) on reduction in our range, by the
binomial theorem. The loop at \(0\) has order 2 or \(2\ell\).

For clarity we give the local specialization argument, following
\cite[\S5.4]{Yun} and \cite[\S6.1]{Zheng}. Take a strict henselization
at the point of the horizontal section over a place of \(K\) above
\(p\). Let \(t\) be a parameter for that section, one of \(x,x-1,1/x\)
in the corresponding coordinate. Let \(m\) be the residual order of
the horizontal inertia generator. It is prime to \(p\). On adjoining
\(T^m=t\) the local ring is again strictly henselian and regular,
with parameters \(T\) and a uniformizer from the base. The cover
has become unramified at the horizontal divisor by tame base
change. It is \'etale off that divisor, so purity makes its
normalization \'etale and thus split over this local ring. This is
the root-cover argument in Abhyankar's lemma
\cite[Tag 0EYG]{Stacks}.

The local image consequently factors through the cyclic cover of
order \(m\), and has order \(m\) because horizontal inertia does.
A section of contact order \(e\) pulls this cover back to inertia
of order \(m/\gcd(m,e)\). Indeed units have \(m\)-th roots over
the strict local trait, so only the valuation matters. A power
prime to \(\ell\) of a unipotent of order \(\ell\) has the same
centralizer. This proves all the claimed labels over \(K\).
Finally \(K\) is unramified at \(p\), so the local inertia group
is unchanged on passing from \(\Q\) to \(K\). In particular
\(p\) need not split.
\end{proof}

We will also use this comparison for a finite cover before
specializing the parameter. Let \(g_\ell=|G(\F_\ell)|\).

\begin{lemma}\label{count}
At a rational prime \(q\notin S\) split completely in \(K\),
with \(q\ne\ell\) and \(q>C g_\ell^2\) for a fixed sufficiently
large \(C\), each conjugacy class in \(G(\F_\ell)\) occurs as
Frobenius for a proportion \(\gg1/g_\ell\) of the parameter
residues in \(\F_q\). We may require the residues to lie in
\(\mc V\) at a chosen place over \(q\).
\end{lemma}

\begin{proof}
The residual torsor is geometrically connected on the generic
curve by Proposition~\ref{comp}. Its normalization over the
projective line is a smooth proper relative curve locally at \(q\).
Away from the three sections we proved \'etaleness above. At a
section, the strict local calculation describes the normalization
as a disjoint union of root covers of order prime to \(q\), with
the new root as relative parameter. This proves smoothness there.
Smooth proper base change on \(H^0\) gives geometric connectedness
on the special fibre. The genus is \(O(g_\ell)\) by tame
Riemann--Hurwitz at the three points.

Twist the cover over \(\F_q\) by a representative of the desired
class, using its inverse if required by the Frobenius convention.
The resulting curve has \(q+1+O(g_\ell\sqrt q)\) rational points
by the Weil bound. At most \(3g_\ell\) lie above the boundary.
On an unramified fibre identify the geometric points with the group.
The twisted fixed-point equation asks for a conjugator from the
Frobenius element to the chosen representative. Thus the number
of points above each matching residue is the centralizer order,
and above other residues is zero. The centralizer has order at most
\(g_\ell\). Removing the bounded number of additional residues
outside \(\mc V\) leaves the claimed lower bound. Compare the
sharper estimate of Zywina \cite[Proposition~5.1]{Hilbert}.
\end{proof}

Here is why the residue determines Frobenius at a rational parameter.
At the chosen place \(w\mid q\) we have \(K_w=\Q_q\). A parameter
reducing to a point of \(\mc V(\F_q)\) gives a section over \(\Z_q\).
Pulling the finite \'etale torsor back along this section identifies
the unramified Frobenius class of the specialized representation
with the class just counted on the special fibre. By the same
specialization, the adjoint Frobenius polynomial is the one in
Proposition~\ref{comp}(3) for every \(\ell\ne q\) in our range.

\section{A bounded power of a character}\label{local}

If a residual image lies in a proper parabolic \(P\), it stabilizes
the determinant line of the Lie algebra of the unipotent radical
of \(P\). We will force the character on this line to have two
incompatible values at one good prime. The first constraint is
arithmetic and applies to every one-dimensional constituent.
Write \(\bar\chi_\ell\) for the mod-\(\ell\) cyclotomic character,
with value \(q\) at arithmetic Frobenius at \(q\ne\ell\).

\begin{proposition}\label{power}
There are positive integers \(B,C\) such that, for every rational
parameter in \(V\), both types, all large enough \(\ell\) and
\(1\le i\le D\), every one-dimensional constituent \(\lambda\)
over \(\overline{\F}_\ell\) of
\(\bigwedge^i\Ad\bar\rho_{G,x,\ell}\) satisfies
\[
                      \lambda^B=\bar\chi_\ell^{\,c},
                           \qquad |c|\le C .                    \tag{7}\label{bounded}
\]
\end{proposition}

Both constants are fixed before \(x\) and \(\ell\). In particular
the proposition includes the case \(\ell\mid ab(a-b)\).
The exponent \(B\) serves two purposes. It removes the finite
inertia characters at all primes other than \(\ell\), however many
there are. At \(\ell\) it controls the ramification index over which
we can apply a theorem on semistable lattices.

\subsection{Uniform control of finite inertia}

We give the argument for the smooth projective families in
Proposition~\ref{comp}. At a place of \(K\) of residue characteristic
\(p\ne\ell\) consider the eigenvalues of actual inertia on cohomology.
At \(p=\ell\) use instead inertia on the potentially semistable
module \(D_{\mathrm{pst}}\), that is, the finite inertial type in the
Weil--Deligne representation. The latter is a different action from
the action of inertia on \(\ell\)-adic cohomology itself.

\begin{lemma}\label{inertia}
The eigenvalues just specified have orders dividing a fixed integer
for all the fibres, all places and all coefficients.
\end{lemma}

\begin{proof}
We adapt the hyperplane argument of Umezaki
\cite[Theorem~2 and p.~936]{Umezaki}, who also points out the use
of the comparison at the coefficient prime. For a smooth projective
variety over the local field and an inertia element \(\sigma\),
Ochiai \cite[Theorem~3.1]{Ochiai} gives a rational integer for
the alternating trace of \(\sigma\), including on the potentially
semistable side. The theorem applies to every positive power of
\(\sigma\). Its eigenvalues in both settings are roots of unity, by
quasi-unipotence away from the coefficient and potential semistability
at the coefficient. Inertia has Frobenius degree zero in Ochiai's
Weil action.

Consider the multiplicity of each eigenvalue counted with the signs
of the cohomological degrees. The resulting signed multiplicities
are invariant under cyclotomic conjugacy. Indeed conjugation preserves
every power sum, and these determine the signed multiplicities.
Thus if an eigenvalue of order \(m\) survives with nonzero signed
multiplicity, \(\varphi(m)\) is at most the sum of the Betti numbers.

Cancellation is the issue. Take successive smooth hyperplane
sections over the infinite local field. Their Betti numbers are
uniformly bounded. To see this, use the fixed projective embedding,
parameterize flags of hyperplanes, and restrict to the opens where
the successive sections are smooth of the expected dimensions.
The smooth proper families there have finitely many connected
base components. Smooth proper base change and Betti comparison
give the required common bound.

Induct on the dimension. For dimension zero the assertion follows
from the degree bound. Below middle degree weak Lefschetz gives an
injection into the cohomology of the next section. Above the middle
use Poincar\'e duality. The potentially semistable functor respects
injections and duality here, and Tate twists have trivial finite
inertial type. Consequently an eigenvalue in middle degree whose
order has not already been bounded cannot cancel against any other
degree. The totient estimate applies. One may take the least common
multiple of the \(m\) with \(\varphi(m)\) at most the maximum total
Betti number in the induction. Disconnected smooth fibres can be
treated together by additivity or after fixing the components over
a bounded extension and increasing the common multiple.
\end{proof}

\subsection{The coefficient prime}

\begin{proof}[Proof of Proposition~\ref{power}]
The bound of Lemma~\ref{inertia} passes to tensor operations,
duals and subquotients, in particular to
\(M=\bigwedge^i\Ad\rho_{G,x,\ell}\) over \(K\).
Multiply the common exponent by \([K:\Q]\) and call the result \(B\).
Since \(K/\Q\) is Galois, this accounts also for inertia at its
ramified primes. At all rational primes different from \(\ell\)
the eigenvalues on any stable lattice reduce to the residual
eigenvalues. Thus \(\lambda^B\) is unramified there.

Take \(\ell>B\) unramified in \(K\), and let \(F=K_w\) for
\(w\mid\ell\). The finite inertia on \(D_{\mathrm{pst}}(M)\)
over \(F\) has exponent dividing \(B\). The wild inertia image is trivial
since it is an \(\ell\)-group. As tame inertia is procyclic, the
totally tamely ramified extension
\[
                           F'=F(\ell^{1/B})
\]
kills this finite type. In particular \(M\) is semistable over
\(F'\). Indeed, over a finite Galois extension of \(F'\) giving
semistability, the inertia subgroup acts trivially on the
semistable module. What remains is semilinear descent along the
maximal unramified subfields. Its invariants still have full
dimension. We need no semistable model for the variety over \(F'\).

Give the cyclotomic character weight \(+1\). The Hodge--Tate
weights of the twisted middle cohomology are in
\([-d/2,d/2]\), so those of \(M\) lie in \([-id,id]\).
Put \(D_0=248\cdot58\) and twist \(M\) by \(D_0\) to put the
weights in \([0,R]\) for \(R=2D_0\). Require \(\ell-1>BR\).
The tame inertia digits on the semisimplified reduction of a
stable lattice over \(F'\) are then between 0 and \(BR\).
Here are the inputs for this step.
Tong Liu \cite[Theorem~2.3.5]{TL} supplies the strongly divisible
lattice in the range \(R\le\ell-2\).
Caruso \cite[Theorems~1.0.2--1.0.4, 6.4.3 and \S7.2]{Caruso}
gives the simple objects, their tame characters and passage to
subquotients in the torsion category when \(BR<\ell-1\).
See Ozeki \cite[Theorem~1.5 and proof]{Ozeki} for the resulting
stable-lattice formulation. One reduces the strongly divisible
module modulo \(\ell\) and uses the simple objects after the
unramified base change for inertia. The statement concerns
semisimplified reduction, which is independent of the lattice.

Write \(\lambda|_{I_\ell}=\bar\chi_\ell^b\). Such a description
exists because a one-dimensional residual character kills wild
inertia, and conjugation by arithmetic Frobenius raises a tame
generator to its \(\ell\)-th power. Hence the character on inertia
takes values in \(\F_\ell^\times\). The passage to \(F\) did not change
inertia. On restriction to \(F'\), the fundamental character of
level one of \(\Q_\ell\) becomes the \(B\)th power of that for \(F'\),
by the relation of the uniformizers. A level-one exponent \(t\)
between 0 and \(\ell-2\) has all digits equal to \(t\) when written
at a higher level \(h\), since the exponent there is
\(t(1+\ell+\cdots+\ell^{h-1})\).
The tame bound therefore gives
\[
                B(b+D_0)\equiv t\pmod{\ell-1},
                         \qquad 0\le t\le BR .
\]
It follows that \(Bb\) has a representative \(c\) with
\(|c|\le BD_0\). Thus \(\lambda^B\bar\chi_\ell^{-c}\) is unramified
at every finite prime of \(\Q\) and hence trivial by Minkowski's
discriminant bound. This proves \eqref{bounded}.
\end{proof}

Dividing the last congruence by \(B\) would lose information. For instance
when \(\ell\equiv2\bmod 3\) the exponent \(b=(\ell+1)/3\) satisfies
\(3b\equiv2\bmod{\ell-1}\), although \(b\) has no bounded representative.
The next step uses precisely the power we have bounded.

\section{One good reduction controls the tail}\label{spectral}

Suppose a prime \(p\notin S\cup\{\ell\}\) dividing \(a-b\) supplies
a regular unipotent \(u\) as in Proposition~\ref{ram}.
One might try to exclude parabolics using just the decomposition
group at \(p\), as suggested by the characteristic-zero argument
in Yun \cite[Proposition~5.8]{Yun}. Arithmetic Frobenius takes \(u\)
to \(u^p\) by conjugation. Hence it lies in the unique Borel containing
\(u\), and its torus part has value \(p\) on each simple root,
by the nonzero simple coordinates of \(u\).
On the radical determinant of a parabolic containing the image this
gives \(p^j\) for a positive sum \(j\) of root heights.
Even if we knew \(\lambda^B=1\), the resulting divisibility
\(\ell\mid p^{jB}-1\) would give a bound depending on \(p\).
Instead we test the line at a second prime \(q\) which can be
chosen small, leaving \(p\) free to vary.

Fix \(B\) from Proposition~\ref{power}. For each \(1\le i\le D\) let
\(m_i\) be the multiplicity of weight zero on
\(\bigwedge^i\gr\) for a maximal torus. The root decomposition
shows that the same integers work in all the characteristics in
use. In addition to the separating condition of \sect{group},
require of \(s\) that
\[
       \operatorname{mult}_1\left(
            \left(\bigwedge\nolimits^i\Ad(s)\right)^B\right)=m_i
                    \qquad (1\le i\le D).                         \tag{8}\label{test}
\]
We count algebraic multiplicities.

To see why separation alone does not suffice, take a split torus
element of \(G_2(\F_{101})\) with simple-root values \(2,2^{18}\),
short root first. The twelve root values are powers of \(2\) with
exponents \(\pm1,\pm18,\pm19,\pm20,\pm21,\pm39\). They are distinct
and avoid \(1\) since \(2\) has order \(100\). Take the maximal
parabolic whose Levi has the long simple root. The other five
positive roots contribute to its radical determinant, which is
\(2^{1+19+20+21+39}=2^{100}=1\).
These five roots and their opposites give two distinct nonzero
weights on \(\bigwedge^5\gr\) that both evaluate to \(1\).
Thus the multiplicity in \eqref{test} is at least \(m_5+2\) for
every \(B\). This example concerns only the torus.

To meet \eqref{test} on a split torus we must avoid
\(\nu(s)^B=1\) for the finitely many nonzero weights \(\nu\),
as well as equality between different root values and between
a root value and one. Each excluded equation is a proper Laurent
polynomial condition. Thus, for every sufficiently large auxiliary
coefficient prime \(\ell_*\), there exists
\(s_*\in G(\F_{\ell_*})\) satisfying both requirements, by clearing
monomials and counting zeros on the split torus. Fix one such
\(\ell_*\) and a conjugacy class for each group, taking the same
\(\ell_*\) for both.

For \(q\notin S\) split in \(K\), \(q\ne\ell_*\), call a residue at
\(q\) a witness for a given type if it lies in \(\mc V\) at the
chosen place and its Frobenius in the \(\ell_*\)-cover belongs to
the chosen class. For every sufficiently large such \(q\),
Lemma~\ref{count} gives a positive proportion of witnesses bounded
below independently of \(q\). Here and below one may choose separate
witnesses for the two types.

\begin{lemma}\label{propagate}
There is a constant \(A\ge2\) with the following property. Suppose
\(x\) gives a witness at \(q\). For every sufficiently large
\(\ell>q^A\), if the residual image at \(x\) contains a regular
unipotent, it is \(G(\F_\ell)\).
\end{lemma}

\begin{proof}
Use the common adjoint polynomial of Proposition~\ref{comp} at \(q\).
The two tests hold in characteristic zero, since any additional
coincidence would persist on reduction at \(\ell_*\). The forced
multiplicities are present in every characteristic. This uses
only the characteristic polynomial. For example, the exterior
eigenvalues are products over subsets of its multiset of roots.

Write \(\alpha\) for any such product and allow all the exterior
powers in \eqref{test}. To preserve both tests on reduction, it
suffices to preserve nonzero differences between adjoint roots of
the polynomial, their nonzero differences from 1, and the nonzero
numbers \(\alpha^B-1\). We also preserve
\[
                         \alpha^B-q^c\quad (0<|c|\le C),          \tag{9}\label{difference}
\]
which are nonzero by the complex absolute values. The splitting
field has degree at most \(248!\). A fixed power of \(q\) clears
the denominators of every number on this list, and the absolute
values of the resulting conjugates are \(O(q^{C'})\) for a
constant \(C'\) depending only on our fixed data.
Each nonzero integer norm is therefore at most \(q^A\) in absolute
value for some common \(A\). No prime \(\ell>q^A\) can erase one of
these differences.

If the image lies in a proper parabolic \(P\) over
\(\overline{\F}_\ell\), take \(i=\dim R_u(P)\). The action on
\(\det\Lie R_u(P)\subset\bigwedge^i\gr\) defines a character of
the original rational Galois group, even if \(P\) is defined only
over an extension of the residue field. At arithmetic Frobenius
at \(q\) its value is the reduction of some \(\alpha\).
By \eqref{bounded} and \eqref{difference} the exponent \(c\)
must vanish. Hence the \(B\)th power of that value is one.

The Frobenius image is separating and so belongs to a maximal
torus of \(P\), which is maximal in \(G\). The determinant line for
this torus has nonzero weight, the sum of a nonempty set of positive
roots for a Borel in \(P\). The zero-weight space already accounts
for all \(m_i\) copies of the eigenvalue \(1\) in \eqref{test}.
The determinant line would supply one more. This rules out \(P\),
so Proposition~\ref{detect} gives the conclusion.
\end{proof}

\section{Counting the exceptions}\label{quantitative}

Fix \(L\) larger than all the constant lower thresholds above,
including those for integral lifting and for the local descriptions.
For a parameter \(x\) to qualify in this section, both residual
images must be full for \emph{every} \(\ell>L\). We count failures
of this same condition in boxes of increasing size. We never adjust
\(L\) to the size of the box.

\begin{proposition}\label{individual}
Among \(2\le x\le N\), at most \(O(N/\log N)\) integers fail to
qualify. Among the rational parameters of height at most \(N\),
at most \(O(N^2/\log N)\) fail.
\end{proposition}

Write \(k=1\) for the integer interval and \(k=2\) for the box
\(|a|\le N,\ 1\le b\le N\). For the congruence estimates we count
all pairs and then restrict the exceptional set to primitive ones.
A set of acceptable residues for \(x\) modulo \(q\) gives the
condition \(b\ne0\bmod q\), \(ab^{-1}\) in that set, on the pair
box. Its proportion in the complete residue box is multiplied by
\(1-1/q\).

\subsection{A second moment for residue conditions}

Take \(m\) distinct primes in \([Y,2Y]\), and for each choose
a set of acceptable residue vectors of proportion \(\alpha_q\ge h>0\).
If \(4Y^2\le N\), the fraction of the box missing them all is
\[
                        \ll \frac1{mh}+\frac{Y^2}{Nh^2}.            \tag{10}\label{moment}
\]
Indeed sum the indicators minus their respective \(\alpha_q\).
On a full period the mixed second moments vanish by the Chinese
remainder theorem, and the diagonal moments are at most \(\alpha_q\).
For a function bounded by one and periodic modulo \(u\le N\) in
each coordinate, the box average differs from the complete average
by \(O_k(u/N)\), by counting residue classes. Thus the second
moment is at most \(\sum_q\alpha_q+O(m^2Y^2/N)\). At every missed
point the square equals \((\sum_q\alpha_q)^2\), proving
\eqref{moment}. We use primes split in the fixed field \(K\),
omitting \(S\), so \(m\gg Y/\log Y\) for large \(Y\) by Chebotarev.

\subsection{Two ranges of coefficient primes}

\begin{proof}[Proof of Proposition~\ref{individual}]
For large \(N\) split the coefficient primes at
\[
                  M(N)=\big(2(\log N)^3\big)^A,
\]
where \(A\) is from Lemma~\ref{propagate}. The split lets us use the
estimate \eqref{moment} twice in different ways.
\begin{center}
\includegraphics[width=.97\linewidth]{ranges.pdf}
\end{center}
\noindent
\emph{The unbounded range.}
Take \(Y=(\log N)^3\) and seek a witness for each type. Since
\(\ell_*\) is fixed, \(h\) can be taken constant. By \eqref{moment}
the proportion missing a witness for either type is
\[
          O\left(\frac{\log\log N}{(\log N)^3}
                        +\frac{(\log N)^6}{N}\right).
\]
A successful witness gives the spectral condition simultaneously
for all \(\ell>M(N)\).

We still need regular unipotence in this range. Put
\(n=|x-1|\) for integers and \(n=|a-b|\) for primitive pairs,
discarding zero. Require at least two different prime factors of
\(n\) outside \(S\). This leaves one available prime \(p\)
even if a factor equals \(\ell\). Its exponent is at most
\(\log_2(2N)<\ell\). In the rational case \(p\nmid b\) by
primitivity. Proposition~\ref{ram} now gives the required unipotent,
so Lemma~\ref{propagate} applies.

There are \(O_S(N/\log N)\) exceptional positive \(n\le 2N\).
In fact each is an integer \(s\) supported on \(S\), times 1 or
a prime power. For \(s\le\sqrt N\) use the elementary prime-power
bound \(O(N/(s\log N))\) and the convergence of \(\sum_s 1/s\).
For larger \(s\) use
\(\sum_{s>\sqrt N}1/s\le N^{-1/4}\sum_s 1/\sqrt s\).
Each exceptional \(n\) costs \(O(N)\) pairs in the height box.

\smallskip
\noindent
\emph{The finite range.}
For each \(L<\ell\le M(N)\), each type and each conjugacy class of
\(G(\F_\ell)\), apply \eqref{moment} with \(Y=N^{1/10}\).
The acceptable residues are those giving the specified class
on the \(\ell\)-cover. Since \(g_\ell\ll\ell^{248}\) is at most
a fixed power of \(\log N\), we have \(Y>Cg_\ell^2\) for large
\(N\). Lemma~\ref{count} gives \(h\gg1/g_\ell\).
There are at most \(g_\ell\) classes in each group, so even after
summing over all these conditions the exceptional proportion is
\(O(N^{-1/10}(\log N)^{C''})\) for a fixed \(C''\).

The residual image of each successful point meets every conjugacy
class. A proper subgroup cannot do this. In the transitive action
on its cosets every element would fix at least one point and the
identity at least two, although the average number of fixed points
is one. This proves fullness in the finite range. Together the
exceptions cost \(O(N^k/\log N)\), including the fixed deletions
from the open. Although the witnesses used to prove this bound can
change with \(N\), the condition defining the set of successful
points was fixed at the outset.
\end{proof}

\section{Passing to the product}\label{productsec}

We recall the group argument because the same coefficient prime
occurs infinitely often. Independence results across primes for
one fixed system, such as those of Serre \cite[\S3.2]{Serre}
and Gajda and Petersen \cite[Theorem~1.1]{GP}, would not on
their own separate those copies.

\begin{lemma}\label{goursat}
Consider any collection of continuous surjections from a profinite group onto
groups \(G(\Z_\ell)\) in the indicated large-prime range.
If any two distinct coordinates of the same type at the same \(\ell\)
have different residual kernels, the induced map to the product is
surjective.
\end{lemma}

\begin{proof}
Each target is topologically perfect. Its closed commutator
subgroup surjects on the simple reduction and Lemma~\ref{span}
applies. The congruence kernel is pro-\(\ell\), so every continuous
surjection onto a finite simple group factors through \(G(\F_\ell)\).
At a given prime the two types
have different orders, with Sylow \(\ell\)-subgroup orders
\(\ell^6\) and \(\ell^{120}\).

At different large primes the residual simple groups also cannot
be isomorphic. A defining-characteristic Sylow subgroup is
nonabelian by the root commutator calculation in Proposition~\ref{detect}.
In the other characteristic
an \(\ell\)-subgroup acts faithfully and semisimply in dimension at
most 248. Its irreducible degrees over an algebraic closure are
powers of \(\ell>248\), so all are one and the subgroup is abelian.

Induct on finite subproducts. If adding one factor gave a proper
closed subdirect product, Goursat's lemma would give a common
nontrivial profinite quotient of that factor and the preceding
product. Take a continuous finite simple quotient. A map from the
preceding product onto a nonabelian simple group factors through
one coordinate, since the coordinate images are commuting normal
subgroups. Thus two residual maps of the same type and prime
would agree up to an automorphism, contrary to the kernel
hypothesis. Fullness of all finite projections gives density in the
infinite product. By continuity the image is compact, hence closed,
so it is the whole product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{integers}]
Keep all qualifying integers of Proposition~\ref{individual}
satisfying \eqref{thin} above the fixed threshold in Lemma~\ref{height}.
By Lemma~\ref{square} the additional loss is
\(O(N^{1-\delta/9})\). Lemma~\ref{span} gives integral
surjectivity at every coordinate, Lemma~\ref{height} excludes
coinciding kernels and Lemma~\ref{goursat} gives \eqref{product}.
\end{proof}

\section{Including rational parameters}\label{rational}

We keep the entire integer set just constructed. There are two
extra difficulties. A prime dividing the denominator now gives
a fourth kind of local information. Also, when we decide whether
to keep a rational of height at most \(N\), we must account for
possible coincidences with retained integers of arbitrarily large
height.

\subsection{Distinguishing the two unipotents}

Let \(p\notin S\cup\{\ell\}\), with \(\ell\) sufficiently large.
If \(v_p(b)=1\) or \(v_p(a-b)=1\), the residual inertia image
has order \(\ell\). We distinguish the two cases by the orders
of the centralizers of generators in \(G(\F_\ell)\).
Each horizontal loop is a fixed matrix in the rational model
of \sect{betti}. The algebraic
centralizers have dimension \(r\) at 1 and dimension \(>r\)
at infinity, by Proposition~\ref{ram} and its proof.
These dimensions persist for large primes. The generators are
conjugate to unit powers of the respective reductions, which
does not change the dimensions.

For a centralizer of dimension \(j\) here the number of rational
points is \(\asymp\ell^j\) uniformly. In a fixed embedding, the
equations of commutation are linear in the group coordinates,
so the degrees and the numbers of components have uniform bounds.
The reduced identity component is defined over the finite field,
is geometrically irreducible and has dimension \(j\). Apply the
bounded-complexity Lang--Weil estimate
\cite[Theorem~2.2.2]{Tao} to it for the lower bound and the
degree bound to the whole centralizer for the upper bound.
Thus the two orders differ above a fixed threshold. Include this
threshold in \(L\) from the start.

Two surjections with the same kernel differ by an abstract
automorphism, which preserves centralizer orders. Hence at a prime
outside \(S\cup\{\ell\}\) occurring to exponent at most one for
both parameters, equal kernels force matching labels. Write
\(t(x)=(a,b,a-b)\). The prime must divide the same entry of
both triples or no entry of either.

\subsection{Counting possible coincidences}

Put \(R_x=R(|ab(a-b)|)\). Consider \(X\) together with all nonintegral
rationals \(x\) qualifying in \sect{quantitative} with
\(R_x\le\Ht(x)^\delta\).
If distinct \(x,y\) have equal residual kernels for one type and one
\(\ell>L\), write
\[
              u_j=\frac{t_j(x)}{t_j(y)}
                  =\pm\frac{A_j}{B_j}\ell^{e_j},
       \qquad 1\le A_j,B_j\le(R_xR_y)^2,\qquad j=1,2,3.           \tag{11}\label{triple}
\]
As in \eqref{ratio} we remove the entire \(\ell\)-part and take
the other fraction in lowest terms. The bound follows from the
four local possibilities and the same estimate \(e+1\le2e\)
at a repeated prime.

The three ratios determine the ordered pair. Indeed the two
additive relations among the entries give
\[
                    (u_1-u_3)y=u_2-u_3,\qquad
                          x=(u_1/u_2)y .
\]
If \(u_1=u_3\), the first equation makes all three ratios equal
and the second gives \(x=y\).

For two nonintegral points of height at most \(N\), each \(A_j,B_j\)
is at most \(N^{4\delta}\). If any \(e_j\) is nonzero there are
at most \(2N\) choices for \(\ell\), and otherwise no prime needs
to be specified. There are \(O(\log^3 N)\) exponent triples.
The six small integers in \eqref{triple} thus give
\(O(N^{1+24\delta}\log^3 N)\) possible ordered pairs.

For each coincidence discard the point of greater height, breaking
ties by a fixed ordering. The rule is independent of \(N\), and
every point discarded by height \(N\) has a partner of height at most \(N\).

\subsection{Keeping the integers}

When a retained integer \(x\) and a nonintegral \(y\) have equal
kernels, we always discard \(y\), even when \(x\) is larger.
Suppose \(\Ht(y)\le N\). One of \(x,x-1\) avoids \(\ell\).
Each of its prime factors outside \(R_x\) divides the product of the
three entries for \(y\), of absolute value at most \(2N^3\).
Thus \(x-1\le 2x^\delta N^3\), so \(x\le N^4\) for large \(N\).
Now each \(A_j,B_j\) is at most \(N^{10\delta}\).
For \(\ell\le2N\) the count in \eqref{triple} therefore costs
\(O(N^{1+60\delta}\log^3 N)\) points. For \(\ell>2N\) the
denominator \(b_y\) of \(y\) is prime to \(\ell\). The second ratio
is \(1/b_y\), so \(b_y\le N^{10\delta}\). This costs at most
\(O(N^{1+10\delta})\) points without summing over \(\ell\).

\begin{proof}[Proof of Theorem~\ref{rationals}]
Omit the nonpositive integers, at a cost \(O(N)\). Add to \(X\)
all nonintegral points surviving the conditions and deletions above.
Since \(\delta=1/100\), every pair-counting loss is
\(o(N^2/\log N)\). The total bound follows from
Proposition~\ref{individual} and Lemma~\ref{square}.
The residual kernels now satisfy Lemma~\ref{goursat}, which gives
the full product after Lemma~\ref{span}.
\end{proof}

\begin{corollary}\label{solvable}
Both products remain full on restriction to the absolute Galois
group of the maximal solvable extension of \(\Q\).
\end{corollary}

\begin{proof}
The quotient of the product by the image of this closed normal
subgroup is prosolvable. It is also topologically perfect by the
proof of Lemma~\ref{goursat}, so every finite continuous quotient is trivial.
\end{proof}

\section{Verification}

In the verification archive, \texttt{checks/verify.py} checks the frame
dimensions in \sect{frame}, the determinant weights and \(\F_{101}\)
example in \sect{spectral}, and finite cases of the bounds in
\eqref{ratio} and \eqref{triple}. The proof is independent of these calculations.

An AI reviewer independently reconstructed the integer density-one
argument from the research notes of 30 December 2026 and supplied
the diagonal projection, the stronger spectral test and the quantitative
and rational extensions. The same reviewer checked the mathematics and exposition
of the 17-page draft of that date and supplied the \(G_2\) example
in \sect{spectral}. There has been no formal verification.

\end{document}